\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Height along a maximizing space curve]{Strict increase of height along every spatial convex hull volume maximizing path}
\begin{abstract}
Let a rectifiable path maximize the volume of its convex
hull among paths of length one in three dimensions. We
prove that the path is a Lipschitz graph over its endpoint
chord. In arclength the unit tangent has bounded variation
and its projection on the chord direction is bounded away
from zero. The distances from the initial point and to
the final point are respectively nondecreasing and
nonincreasing. The proof uses reattachment at cuts and
a comparison between endpoint pressure and the vector
areas of facets containing both ends. The graph reduction
does not assume convexity in the sense of ordered
determinants or proximity to the helix.
\end{abstract}
\maketitle

\section{The spatial path problem}
Let $W(\gamma)=6\vol_3(\conv\gamma([0,1]))$ and let
$M$ be its maximum over paths of traversal length at most
one. This is the path problem of Zalgaller discussed in
\cite[II.4]{K}. Compactness after translation and constant
speed parametrization gives existence. The helix
$(\cos t,\sin t,t/\sqrt2)$, $0\le t\le2\pi$, rescaled
to length one gives $M\ge1/(3\sqrt3\pi)$ as in \cite{V}.

\begin{theorem}\label{main}
Let $\gamma$ be any maximizer, parametrized by arclength,
with $\gamma(0)=0$, $\gamma(1)=D$. Then $1/3\le|D|\le1/\sqrt3$.
The unit tangent $\tau$ has bounded variation and there is
$c=c(\gamma)>0$ such that
\[
        D\cdot(\gamma(t)-\gamma(s))\ge c(t-s)
                          \qquad (0\le s<t\le1).
\]
In particular the path is injective and is a Lipschitz
graph over its chord. Moreover $|\gamma(t)|$ is
nondecreasing and $|D-\gamma(t)|$ is nonincreasing.
\end{theorem}
The conclusion is for paths, with no changes to the
admissible traversal length. A tree with a junction
cannot in general be traversed at its Hausdorff length.
The theorem is stronger than monotonicity in the chord
direction and does not give a uniform graph constant.

\section{A measure of supporting triangles}
Write $K$ for the hull. We use the pressure argument
of \cite{Leaves,Haus} in a form allowing arbitrary
supporting faces. Take finite samples along the curve
including the endpoints with mesh tending to zero.
Triangulate the boundary of each sample hull with its
extreme points and choose one parameter label per vertex.
For a triangle of area $A$ with outer unit normal $n$,
give each of its three labels mass $2A$ at $n$.
The resulting measures on $[0,1]\times S^2$ have bounded
mass since all hulls lie in a fixed ball and surface
area is bounded, for instance by the projection formula.
Take a weak limit $\mu$. At every point $(s,n)$ of
its support the plane normal to $n$ at $\gamma(s)$
supports $K$, with $n$ outward.
Set $\sigma(ds)=\int n\,\mu(ds,dn)$.

For a continuously differentiable vector field $f$
along the parameter interval one has
\begin{equation}\label{pressure}
         \int f\cdot d\sigma=3M\int_0^1\tau\cdot f'\,ds .
\end{equation}
To verify this, take $f(s)=a(s)v$ with $v$ fixed.
Moving the samples by $t f$ makes hull volume convex
in $t$. In projection along $v$ each fibre has upper
endpoint the maximum of affine functions on fixed
barycentric representations, and lower endpoint a
minimum. At zero the oriented determinant sum over the
chosen triangles is a local lower bound, exact at zero.
Indeed cone to a fixed interior point, as in \cite{Leaves}.
The resulting piecewise affine deformation of the solid
is injective for small enough $|t|$ since its displacement
has Lipschitz constant less than one. Differentiation
gives $2A n$ per vertex per incident triangle after
cancellation around the vertex. Convexity extends this
affine lower bound to every real $t$. Passing to the
limit for fixed $t$ gives
\[
      M+t\int f\cdot d\sigma\le W(\gamma+tf)
                              \le M L(\gamma+tf)^3 ,
\]
where $L$ denotes length. The length derivative is the
integral in \eqref{pressure}, by dominated convergence.
Both signs of $t$ give equality of the derivatives.
Linearity gives \eqref{pressure} for general $f$.

Thus the tangent has distributional derivative a finite
measure on the interior and has a bounded variation
representative with one-sided unit limits. Integration
by parts gives
\begin{equation}\label{ends}
       \sigma(\{0\})=-3M\tau(0+),\qquad
       \sigma(\{1\})= 3M\tau(1-).
\end{equation}
We will also use
\begin{equation}\label{iso}
                 \int_0^1\tau\tau^t\,ds=I/3.
\end{equation}
Indeed apply $I+tA$ to the whole path. The derivative
of the volume factor is $\operatorname{tr}A$ and that
of length is $\int\tau^t A\tau$. Stationarity after
normalization for every $A$ gives \eqref{iso}.

\section{Cutting and reversing}
At a differentiability point $s$ with unit tangent $u$
put $p=\gamma(s)$. Write $G(v)$ for six times the hull
volume after translation of the part from $s$ to $1$
by $v$, retaining both copies of $p$. The translation
estimate of \cite[Section 4]{Strain} gives
\[
                      G(v)\ge M+3M u\cdot v .
\]
For clarity, $G$ is convex on lines by the fibre argument,
and $G(v)\le M(1+|v|)^3$ by joining the two pieces.
For $v=-tu$ delete the first length $t$ of the translated
piece and join the new ends at cost $o(t)$. The removed
interval is within $o(t)$ of the preceding length $t$ by
differentiability. Thus $G(-tu)\le M-3Mt+o(t)$ as
$t\downarrow0$, using a fixed interior ball to compare
volumes by dilation. A supporting affine function of
$G$ at zero must therefore have slope $3M u$, proving
the estimate. By taking nearby differentiability points
and using Hausdorff continuity of both parts it holds
for either one-sided tangent at every interior cut.

Three translations give paths of the original length.
For $v=-p$ reverse the first piece and attach the second
at zero. For $v=p-D$ reverse the second piece to start
at $p$. For $v=-D$ follow the translated second piece
to zero and then the first. Consequently
\begin{equation}\label{switch}
        u\cdot p\ge0,\qquad u\cdot(D-p)\ge0,\qquad
        G(-D)=M\ \text{ if }\ u\cdot D=0.
\end{equation}
Differentiating squared distances gives their asserted
monotonicity. In particular $D\ne0$, since otherwise
$|\gamma(s)|$ would vanish everywhere. For $z=D/|D|$
we have $0\le z\cdot\tau\le1$ almost everywhere. Its
mean is $|D|$ and its mean square is $1/3$ by
\eqref{iso}. This proves the bounds on $|D|$.

\section{Faces and the endpoint mass}
We show first that a supporting plane containing a
two-dimensional face of $K$ contains exactly three
curve labels, with noncollinear images. Suppose there
were more. Four distinct labels on the plane give
affinely dependent images, so some point has two
convex representations with distinct weights on these
labels. The point need not be interior to the face.
Choose a smooth scalar function on the parameter interval
whose averages on the two representations differ.
By mixing both with the same representations of a small
triangle in the face at fixed fraction, the discrepancy
persists on a set of positive planar area.

Move the curve parallel to the outer normal with that
scalar velocity. On each of the indicated fibres the
upper endpoint at zero has two maximizing representations
of different slopes. The sum of the upper heights at
$t$ and $-t$ exceeds twice the original height by at
least a fixed positive multiple of $|t|$ there. On all
other fibres convexity gives a nonnegative second
difference, as it also does for the negative lower
height. Integration contradicts the differentiability
at zero proved with \eqref{pressure}. A planar face
is the hull of the contacts, proving the assertion.

\begin{lemma}\label{endpoint}
One has $\tau(1-)\cdot D>0$ and $\tau(0+)\cdot D>0$.
\end{lemma}
\begin{proof}
Suppose the first scalar product is zero. By
\eqref{ends}, almost every normal in the terminal mass
of $\mu$ is perpendicular to $D$, since it has nonnegative
scalar product with $D$ by support at the terminal point.
Thus these planes contain the whole endpoint chord.

We justify that only planar facets containing the chord
contribute to this mass, each with vector contribution
twice its area times the outward normal. Use radial
projection from a fixed interior point of $K$. For
each sample triangle, interpolate its three label masses
at its surface points with barycentric weights, against
six times surface area. Integration recovers the measure
used above. Over solid angle the area factor is squared
radial distance divided by the cosine with the outward
normal, uniformly bounded using a common interior ball.
Radial points converge by hull convergence.

One may pass jointly to a weak limit recording the ray,
the three labels, their weights and the normal with
this bounded density. In the limit the labels with
positive weights are contacts of the supporting plane
and represent the radial point by those weights. This
follows by the closed barycentric and support conditions.
For terminal weight at a normal perpendicular to $D$,
a face of dimension at most one places that radial point
on the line of the chord. Those rays have zero solid
angle. There are at most two planar facets containing
the chord, since projection along the chord gives a
planar convex set with at most two boundary segments
through the projected point, counting maximal segments.
Equivalently, their normals are the two possible extreme
rays of the planar normal cone there.

Over the relative interior of each such triangular
facet the supporting normal is unique. Thus the area
factor converges there to the one for that facet and
the three barycentric weights are unique by the preceding
contact result. The facet boundary again has zero solid
angle. Integrating the terminal coordinate gives exactly
twice the facet area. This establishes the claimed mass
formula, also when one or both possible facets are absent.

In particular the terminal vector has norm of the form
\[
                       |D\times(\gamma(b)-\gamma(a))|
\]
for $0\le a\le b\le1$. With two facets their orientations
on the common edge are opposite, with one use the
initial point as the missing third vertex, and with
none the vector is zero.

Put $l=b-a$. The linear map
$Tf=\int_0^1 f\tau\,ds$ from $L^2[0,1]$ to $\R^3$ has
norm $1/\sqrt3$ by \eqref{iso}, since $TT^*=I/3$.
We have $D=T1$ and
\[
  \gamma(b)-\gamma(a)-lD=T(\mathbf{1}_{[a,b]}-l).
\]
The function on the right has squared norm $l(1-l)$.
Thus the terminal vector has norm at most
$\sqrt{l(1-l)}/3\le1/6$. But \eqref{ends} requires
\[
                    3M\ge1/(\sqrt3\pi)>1/6 .
\]
This contradiction gives strict positivity, since
nonnegativity follows by support. Reverse the traversal
for the initial endpoint.
\end{proof}

\section{Cyclic rearrangement}
If either tangent limit at an interior cut is
perpendicular to $D$, the third rearrangement in
\eqref{switch} gives a maximizing path going from
$p-D$ to $p$. Its chord vector is again $D$. Its
initial tangent is the old right limit at the cut,
and its terminal tangent is the old left limit.
Lemma~\ref{endpoint} contradicts perpendicularity of
either one.

It follows that both one-sided limits have positive
scalar product with $D$ everywhere they exist, including
the appropriate endpoints. Their infimum on this path
is positive. Otherwise take a sequence of parameters
approaching some point from one side and use the
corresponding one-sided limit, which also controls
nearby one-sided limits by bounded variation. Integration
proves Theorem~\ref{main}.

\begin{corollary}
After an isometry the unrestricted maximum is attained
by a graph $(X(h),h)$, $0\le h\le H$, with
$X(0)=X(H)=0$, $1/3\le H\le1/\sqrt3$, and
$X'\in BV$. In these coordinates almost everywhere
\[
                 -h\le X\cdot X'\le H-h .
\]
\end{corollary}
\begin{proof}
Take the third axis along the chord. Its height
coordinate is bi-Lipschitz in arclength by the theorem.
The ratio of the horizontal velocity to the vertical
one has bounded variation since the denominator is
bounded below, and monotone reparametrization preserves
that property. The two inequalities are the derivatives
of the squared-distance tests.
\end{proof}

The file \texttt{Item20Height.lean} checks the supporting
cut inequalities, centred determinant and area estimates,
strict numerical gap and scalar inverse estimate.
The measure argument, facet rigidity, rearrangements
and graph theorem are written proofs.

\end{document}